\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{Global timing ambiguity and its removal in a single draw of common Gaussian diffusion}
\hypersetup{pdftitle={\papertitle},pdfauthor={Lin Tao},pdfsubject={Quantum metrology}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Nzero}{\mathbb N_0}
\newcommand{\Torus}{\mathbb T}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\risk}{\mathcal R}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\ee}{\mathrm e}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\begin{document}
\begin{center}
{\LARGE\bfseries Global timing ambiguity and its removal\\[2pt]
in a single draw of common Gaussian diffusion\par}
\vspace{9pt}
\small Lin Tao\\
Independent Researcher, Shanghai, China\\
Correspondence: \texttt{teller.lin@outlook.com}\\
ORCID: 0009-0004-1291-515X
\end{center}
\begin{abstract}
How much can a single terminal measurement reveal about elapsed time when all clocks share one Gaussian drift? We study integer-spectrum clocks with equal signal couplings and drift variance proportional to elapsed time. The loss is worst-case mean absolute error on a fixed real interval shorter than one period. With noise coefficients one and the golden ratio, a shift in time and drift leaves every conditional unitary unchanged. Overlap of the shifted Gaussian laws gives a strictly positive error floor at any energy. Adding a third clock with noise coefficient equal to the square root of three changes the minimax error to order inverse total mean energy. Neither experiment has a nontrivial passive decoherence-free subspace. An algebraic norm separates competing phase windings on a growing drift interval. Product sine states, one finite Fourier measurement and a grid decoder achieve the rate including the full Gaussian tail. A trace-distance argument gives the matching lower bound for arbitrary normal inputs under the same mean constraint. The construction assumes calibrated phase preparation and readout.
\end{abstract}

\section{Introduction}

Common phase noise can be rejected by differential sensing or by encoding in
protected degrees of freedom. Phase diffusion, including collective dephasing
in frequency estimation, has also motivated local and Bayesian precision
bounds \cite{genoni,macieszczak,landini,faist}. A different question arises
when an unknown elapsed time belongs to a fixed real interval rather than a
shrinking neighborhood: the phases supplied by integer spectra are periodic.
A growing signal frequency with small relative noise need not identify the
winding number, even in the absence of measurement error.

We isolate this distinction in an exactly specified channel. Two integer-
spectrum clocks with noise couplings in an irrational ratio admit approximate
noise-null encodings, but their conditional unitaries have exact joint
winding aliases for distinct elapsed times in every nonzero time window. A
third clock with a specified, fixed algebraic coefficient removes those
aliases on a window shorter than the common period. Global identifiability
is then quantitatively stable on a drift strip that grows slowly with the
energy budget. Crucially, the entire random drift distribution is retained
in the experiment and in the loss.

The main result is a paired minimax theorem for these two particular models.
It uses established phase measurements and elementary Diophantine and
statistical tools, not a new measurement principle. The comparison with
broad-prior noisy distributed sensing, approximate noise-free codes,
reference-frame restrictions, and classical phase unwrapping is given in
Sec.~\ref{sec:discussion}.

\section{The experiment and the risk}\label{sec:model}

Use units in which the common angular frequency and energy quantum are one
(physical time is multiplied by the angular frequency and energy is divided
by the quantum). For $m=2$ or $3$ the Hilbert space has orthonormal number
basis $\ket{\mathbf n}$ with $\mathbf n\in\Nzero^m$, where
\begin{equation}
 H=\sum_{i=1}^{m}N_i,\qquad L=\sum_{i=1}^{m}\lambda_iN_i,\qquad
 N_i\ket{\mathbf n}=n_i\ket{\mathbf n}.
\end{equation}
The noise vectors are fixed throughout:
\begin{equation}
 \boldsymbol\lambda^{(2)}=(1,\alpha),\qquad
 \boldsymbol\lambda^{(3)}=(1,\alpha,\gamma),\qquad
 \alpha=\frac{1+\sqrt5}{2},\quad \gamma=\sqrt3.
\end{equation}
The unknown elapsed time is $t\in I=[T,2T]$, with fixed $0<T<2\pi$ for
the comparison. The two-clock obstruction below holds more generally for
any fixed $T>0$. For fixed $\kappa>0$, the single integrated drift is
$X_t\sim\mathcal N(0,\kappa t)$. Write
\begin{align}
 g_t(x)&=\frac{\exp[-x^2/(2\kappa t)]}{\sqrt{2\pi\kappa t}},\\
 U(t,x)&=\ee^{-i(tH+xL)},\qquad
 \rho_t=\int_{\R}g_t(x)U(t,x)\rho U(t,x)^\dagger\,\dd x.
 \label{eq:channel}
\end{align}
The diagonal unitaries are strongly continuous in $x$ by dominated
convergence in the number basis. Finite-rank approximation of a trace-class
$\rho$ then gives trace-norm continuity of $U(t,x)\rho U(t,x)^\dagger$.
Thus \eqref{eq:channel} is a trace-class Bochner integral. For each Borel
$B\subset I$, the bounded operator $M(B)$ defines a continuous trace
functional, so the associated conditional probabilities are measurable and
their trace is obtained by integration.
The noise law is time dependent, and $H$ and $L$ commute.
The same realization $X_t$ acts on every clock, and there is no environment
record. In the number basis the exact channel is
\begin{equation}
 (\rho_t)_{\mathbf n,\mathbf n'}=\rho_{\mathbf n,\mathbf n'}
 \exp\!\left[-it\sum_i(n_i-n'_i)
 -\frac{\kappa t}{2}\left(\sum_i\lambda_i(n_i-n'_i)\right)^2\right].
 \label{eq:matrix-channel}
\end{equation}

A preparation $\rho$ and a single terminal POVM may depend on
$E,T,\kappa,\boldsymbol\lambda$, but not on $t$ or the realized drift. We
write $\Tr(\rho H):=\sum_{\mathbf n}(\sum_i n_i)
\langle\mathbf n|\rho|\mathbf n\rangle\in[0,\infty]$ for the
extended spectral first moment, not an operator product required to be
trace class. We impose $\Tr(\rho H)\le E$, including baseline occupations. There is no intermediate sensing or control,
independent repetition of the waiting interval, additional system sensing
$t$, or postselection. Calibrated phase-sensitive preparation and readout
are permitted. The budget counts the clocks, not the cost of a separate
apparatus implementing these permissions; in particular we do not impose
an energy-conserving autonomous measurement with a finite reference.

An arbitrary estimator can be included in the POVM $M(\dd z)$ with output
$z\in I$, since clipping to $I$ cannot increase absolute error. Define
\begin{equation}
 \risk_E^{(m)}=
 \inf_{\substack{\rho,M:\,\Tr(\rho H)\le E}}
 \sup_{t\in I}\int_I\abs{z-t}\,\Tr[\rho_t M(\dd z)].
 \label{eq:risk}
\end{equation}
The infimum can be over all normal density operators and arbitrary POVMs;
all upper bounds below use finite occupation support and a finite terminal
POVM. The conclusions therefore also hold if the infimum is restricted to
finite-support preparations. The loss is unconditional mean absolute
error in the real elapsed time, not a periodic cost.

\begin{theorem}[Two versus three clocks]\label{thm:main}
For fixed $0<T<2\pi$ and $\kappa>0$, in the channel
\eqref{eq:channel} and under the permissions above,
\begin{equation}
 \boxed{\risk_E^{(2)}=\Theta(1),\qquad
        \risk_E^{(3)}=\Theta(E^{-1})\quad(E\to\infty).}
 \label{eq:main}
\end{equation}
Constants may depend on the fixed window, noise rate and specified
couplings. Neither noise vector admits a nontrivial passive
signal-carrying exact decoherence-free subspace. The two-clock lower bound
holds even without an energy bound, and the three-clock order-matching
lower bound applies to arbitrary normal states with the stated total mean
cap, without a maximum energy or variance constraint.
\end{theorem}

\noindent The proof occupies Secs.~\ref{sec:two}--\ref{sec:converse}.
We first observe that the conditional unitaries depend on the parameters
only through the wrapped phases
\begin{equation}
 Y_m(t,x)=(t+\lambda_1x,\ldots,t+\lambda_mx)\pmod{2\pi}
 \in\Torus^m,\qquad \Torus=\R/(2\pi\Z).
 \label{eq:torus}
\end{equation}
Any actual POVM output is a Markov postprocessing of these ideal phases,
conditional on the given preparation. The ideal wrapped-phase experiment
is thus an upper experiment for a converse, not a free measurement resource.
Replacing the phases by their unwrapped values would change the problem.

\section{Two clocks: exact winding and positive overlap}\label{sec:two}

\begin{lemma}[Uniform positive floor]\label{lem:floor}
Let $F_0=0$, $F_1=1$ and $F_{j+1}=F_j+F_{j-1}$. Choose the smallest
$j\ge2$ for which $\delta=2\pi\alpha^{-j}\le T/2$, and put
\begin{equation}
 r=2\pi\alpha(-1)^jF_j,\qquad t_0=T,\quad t_1=T+\delta,
 \qquad \sigma=\sqrt{\kappa T}.
\end{equation}
With $A=\int_{\R}\min\{g_{t_0}(x),g_{t_1}(x+r)\}\,\dd x$,
for all $E\ge0$,
\begin{equation}
 \frac{T}{2}\ge\risk_E^{(2)}\ge\frac{\delta A}{2}
 \ge\frac{\delta}{2\sqrt\pi}
 \exp\!\left[-\frac12\left(1+\frac{|r|}{2\sigma}\right)^2\right]>0.
 \label{eq:floor}
\end{equation}
\end{lemma}

\begin{proof}
An exact equality of the conditional unitaries at $(t,x)$ and
$(t+\delta,x+r)$ follows if
\begin{equation}
 \delta+r=2\pi k_1,\qquad \delta+\alpha r=2\pi k_2,
 \qquad k_1,k_2\in\Z.
\end{equation}
Writing $d=k_2-k_1$ and using $(\alpha-1)^{-1}=\alpha$ gives
$r=2\pi\alpha d$ and $\delta=2\pi(k_1-\alpha d)$.
The Fibonacci identity
\begin{equation}
 F_{j+1}-\alpha F_j=(-1)^j\alpha^{-j}
\end{equation}
follows from the recursion (the error is multiplied by $-1/\alpha$ at
each step). Taking $d=(-1)^jF_j$, $k_1=(-1)^jF_{j+1}$ and
$k_2=k_1+d$ gives the announced $r,\delta$. These are finite, fixed
numbers independent of the state, POVM and energy budget. The two times
are distinct and belong to $I$, and
\begin{equation}
 U(t_1,x+r)=U(t_0,x)\qquad\text{for every }x\in\R.
 \label{eq:exactalias}
\end{equation}
The identity holds on the entire occupation lattice, not merely on some
selected coherences. Winding integers need not be nonnegative; the actual
occupations always are.

For any protocol let $K(x,\dd z)$ be the conditional law of its estimator
at $(t_0,x)$. By \eqref{eq:exactalias}, changing the integration variable
at $t_1$ gives estimator laws
\begin{align}
 P_0(\dd z)&=\int_{\R} g_{t_0}(x)K(x,\dd z)\,\dd x,\\
 P_1(\dd z)&=\int_{\R} g_{t_1}(x+r)K(x,\dd z)\,\dd x.
\end{align}
They both dominate the subprobability measure
\begin{equation}
 Q(\dd z)=\int_{\R}\min\{g_{t_0}(x),g_{t_1}(x+r)\}
 K(x,\dd z)\,\dd x,
\end{equation}
whose mass is $A>0$. Both correct, unequal Gaussian variances are
included. The triangle inequality $|z-t_0|+|z-t_1|\ge\delta$ integrated
against $Q$ implies that the larger of the two expected losses is at least
$\delta A/2$.

On the interval $[-r/2-\sigma,-r/2+\sigma]$ of length $2\sigma$,
both Gaussian arguments have magnitude at most $|r|/2+\sigma$.
For either argument $y$ and any $t\in I$,
\begin{equation}
 g_t(y)\ge\frac{1}{2\sqrt\pi\,\sigma}
 \exp\!\left[-\frac{(|r|/2+\sigma)^2}{2\sigma^2}\right].
\end{equation}
Integration proves the explicit overlap bound. The constant estimator
$3T/2$ has worst-case loss $T/2$, proving the upper bound.
\end{proof}

This floor can be very small; its significance is that it is strictly
positive at fixed parameters, even as $E\to\infty$. It is not a universal
practical resolution scale. The same common measure also proves
$\max_{i=0,1}\Prob_{t_i}(|\hat t-t_i|\ge\delta/2)\ge A/2$, ruling out
uniform consistency in probability. Increasing the energy or including
more integer harmonics of the same two wrapped phases cannot evade the
full-unitary identity.

\subsection{Approximate noise protection does not unwrap time}

For clarity, consider a finite, genuinely low-noise two-clock code. For
$h\ge3$, set $q=F_h$, $p=F_{h+1}$, $M_0=\lfloor\sqrt q\rfloor$ and use
\begin{equation}
 \ket{v}_{c}=\ket{p(M_0-v),qv},\qquad v=0,\ldots,M_0.
\end{equation}
Its signal eigenvalues are $pM_0+kv$ and its noise eigenvalues are
$pM_0+\epsilon v$, where
\begin{equation}
 k=q-p=-F_{h-1},\qquad \epsilon=\alpha q-p=(-1)^{h+1}\alpha^{-h}.
\end{equation}
Thus the signal increment grows in magnitude as $\Theta(q)$ and the noise
increment is $\Theta(q^{-1})$ in magnitude. All occupations are legal.
A sine state with amplitudes proportional to
$\sin[\pi(v+1)/(M_0+2)]$ has symmetric probabilities and true total mean
charge $E_h=M_0(p+q)/2=\Theta(q^{3/2})$. Removing the scalar part of the
noise generator leaves norm $M_0|\epsilon|/2$ on the code. Averaging the
unitary distance bound over the full Gaussian yields, for any code state,
\begin{equation}
 \sup_{t\in I}\frac12\norm{\rho_t-\rho_t^{\rm noiseless}}_1
 \le\frac{M_0|\epsilon|}{2}\sqrt{2\kappa T}=O(q^{-1/2}).
\end{equation}
The finite phase readout of Sec.~\ref{sec:measurement}, applied to the
code label $v$, measures $kt+\epsilon X_t$ modulo $2\pi$. Its conditional
circular mean absolute error is $O(M_0^{-1})$ by the moment bound there.
An observed angle $\varphi$ gives $\varphi/k=-\varphi/|k|$
modulo $2\pi/|k|$. The mean circular error in time is at most
$O((M_0|k|)^{-1})+O(|\epsilon|/|k|)=O(E_h^{-1})$, using the full
Gaussian first absolute moment with fixed $\kappa T$. But this time period shrinks as
$\Theta(q^{-1})$; the circular bound gives no real-time accuracy over the
fixed window. Lemma~\ref{lem:floor} applies to this code and to all other
protocols. This explicitly separates small code noise from global timing
identifiability.

\section{Three clocks: quantitative winding separation}\label{sec:arithmetic}

For either noise vector in the theorem, distinct integer occupation
vectors have distinct eigenvalues of $L$: for two clocks this follows
from the irrationality of $\alpha$, and for three from the rational
independence of $1,\alpha,\gamma$. To see the latter, use the automorphism
of $\mathbb Q(\sqrt5,\sqrt3)$ that changes the sign of $\sqrt3$ but fixes
$\sqrt5$; it exists since $\sqrt3\notin\mathbb Q(\sqrt5)$. Then use the
irrationality of $\alpha$. Consequently a common
eigenspace of the conditional noise unitaries is one-dimensional. There
is no nontrivial passive exact decoherence-free code or multiplicity
subsystem of this diagonal noise action. This does not rule out error
correction with different resource permissions.

For three clocks abbreviate $Y=Y_3$ and set
\begin{equation}
 a=\alpha-1,\qquad b=\gamma-1,\qquad
 \beta=b/a=\alpha(\sqrt3-1),\qquad C=1+2/a.
\end{equation}
Here $0<a,b<1$ and $\beta$ is irrational (again use the automorphism
changing the sign of $\sqrt3$). Exact equality of phase triples for
$(t,x)$ and $(t',x')$, with $\delta=t'-t$, $r=x'-x$, requires
$ar=2\pi d$, $br=2\pi e$, and $\delta+r=2\pi k_1$ for integers
$d,e,k_1$. Thus $e=\beta d$ forces $d=e=0$, then $r=0$, and
$\delta=2\pi k_1$. Since $|\delta|\le T<2\pi$, we get $\delta=0$.
The phase map is injective on $I\times\R$, but injectivity alone is not
a useful quantitative bound in the presence of noise.

Let $d_{\Torus}$ denote shortest circular distance and let $d_\infty$
be the maximum of the three circular distances.
\begin{lemma}[Finite-strip stability]\label{lem:stability}
For $R\ge0$ define
\begin{equation}
 s_R=\min\left\{1,\frac{\pi}{432(1+\beta)(1+R)^3},
                     \frac{2\pi-T}{2C}\right\}>0.
 \label{eq:threshold}
\end{equation}
If $(t,x),(t',x')\in I\times[-R,R]$ and
$s=d_\infty(Y(t,x),Y(t',x'))\le s_R$, then
\begin{equation}
 |t'-t|\le Cs,\qquad |x'-x|\le2s/a.
 \label{eq:stability}
\end{equation}
\end{lemma}
\begin{proof}
There exist winding integers $k_1,k_2,k_3$ with
\begin{align*}
 |\delta+r-2\pi k_1|&\le s,\\
 |\delta+\alpha r-2\pi k_2|&\le s,\\
 |\delta+\gamma r-2\pi k_3|&\le s.
\end{align*}
Writing $d=k_2-k_1$, $e=k_3-k_1$, subtraction and elimination of $r$ give
\begin{equation}
 |ar-2\pi d|,\ |br-2\pi e|\le2s,\qquad
 |e-\beta d|\le (1+\beta)s/\pi.
 \label{eq:winding}
\end{equation}
Since $|r|\le2R$ and $s\le1$, both $|d|$ and $|e|$ are at most
$(R+1)/\pi\le R+1$.

The number $\beta$ is an algebraic integer in the degree-four field
$K=\mathbb Q(\sqrt5,\sqrt3)$. Its four conjugates have the form
$\alpha_\pm(\pm\sqrt3-1)$, where $\alpha_\pm=(1\pm\sqrt5)/2$, and
all have magnitude less than $5$. For $(d,e)\ne(0,0)$, the field norm of
$e-\beta d$ is a nonzero integer. In detail, first taking the norm over
the two signs of $\sqrt3$ gives
\begin{align*}
 (e+d\alpha)^2-3d^2\alpha^2&=A_0+B_0\alpha,\\
 A_0&=e^2-2d^2,\qquad B_0=2ed-2d^2.
\end{align*}
Using $\alpha^2=\alpha+1$, the remaining norm is
$A_0^2+A_0B_0-B_0^2$, or explicitly
\begin{equation}
 \operatorname{Norm}_{K/\mathbb Q}(e-\beta d)
 = e^4+2e^3d-10e^2d^2+4ed^3+4d^4.
 \label{eq:normpoly}
\end{equation}
Bounding the other three
conjugate factors gives
\begin{equation}
 1\le |\operatorname{Norm}_{K/\mathbb Q}(e-\beta d)|
 \le |e-\beta d|(|e|+5|d|)^3,
\end{equation}
and hence
\begin{equation}
 |e-\beta d|\ge [6(1+R)]^{-3}.
 \label{eq:normbound}
\end{equation}
But \eqref{eq:threshold} and \eqref{eq:winding} give
$|e-\beta d|\le[432(1+R)^3]^{-1}$, strictly smaller than
\eqref{eq:normbound}. Therefore $d=e=0$.

We now have $|r|\le2s/a$ and $|\delta-2\pi k_1|\le Cs$. If
$k_1\ne0$, the left side is at least $2\pi-T$, while the right side
is at most $(2\pi-T)/2$. Thus $k_1=0$, proving \eqref{eq:stability}.
\end{proof}

This estimate covers all winding integers on the drift strip, not a
sequence of occupation differences chosen to approximate a noise-null
plane. It quantitatively excludes nonlocal near returns at phase
resolution $O((1+R)^{-3})$. No optimal Diophantine exponent is claimed.
The final exclusion of $k_1\ne0$ is essential for recovering real time,
not merely relative phases. If the window includes a time difference
$2\pi$, the phase triples agree at the same drift because
$\ee^{-2\pi iH}=\mathbf1$, and positive Gaussian overlap again implies a floor.
Indeed, for $T\ge 2\pi$ take $t_0=T$, $t_1=T+2\pi$ and $r=0$
in the common-measure argument of Lemma~\ref{lem:floor}. For three clocks
this yields $\risk_E^{(3)}\ge\pi\int_\R\min(g_T,g_{T+2\pi})\,\dd x>0$,
including the endpoint $T=2\pi$.

\section{A finite preparation and one terminal POVM}\label{sec:measurement}

For $E\ge3/2$ take $N=\lfloor 2E/3\rfloor\ge1$, $J=N+2$, and prepare
on each clock the sine state
\begin{equation}
 \ket{s_N}=\sum_{n=0}^{N}c_n\ket n,\qquad
 c_n=\sqrt{2/J}\sin\!\left(\frac{\pi(n+1)}{J}\right).
 \label{eq:sine}
\end{equation}
The trigonometric sum normalizes the state, and $c_{N-n}=c_n$ gives
$\langle N_i\rangle=N/2$. The joint product state has support
$\{0,\ldots,N\}^3$ and true total mean charge $3N/2\le E$. No
negative occupation, additional signal generator, or free baseline is used.

Let $\phi_j=2\pi j/J$ for $0\le j<J$. On the one-clock support use the
positive effects
\begin{equation}
 \ket{w_j}=\sum_{n=0}^{N}\ee^{-in\phi_j}\ket n,\qquad
 P_j=J^{-1}\ket{w_j}\!\bra{w_j},
 \label{eq:povm}
\end{equation}
where $\bra{w_j}$ denotes the adjoint. Discrete Fourier orthogonality
implies $\sum_jP_j=\Pi_N$, the support projection, since $N<J$. On
three clocks the effects $P_{j_1}\otimes P_{j_2}\otimes P_{j_3}$ together
with $1-\Pi_N^{\otimes3}$ form one full-space POVM of $J^3+1$ outcomes.
The complementary outcome has exactly zero probability under the stated
preparation and diagonal channel; it is included, not postselected away.
The record is a triple from one simultaneous terminal readout.

The conditional single-clock probability at any real phase $\theta$ is
\begin{equation}
 p_j(\theta)=\frac1J\left|\sum_{n=0}^{N}
             c_n\ee^{-in(\theta-\phi_j)}\right|^2.
 \label{eq:conditional}
\end{equation}
The raw unconditional probability of the joint outcome $\mathbf j$ is
\begin{equation}
 P_t(\mathbf j)=\int_{\R}g_t(x)\prod_{i=1}^{3}
                     p_{j_i}(t+\lambda_i x)\,\dd x.
 \label{eq:raw}
\end{equation}
For direct evaluation, this is the finite sum
\begin{align}
 P_t(\mathbf j)=\frac{1}{J^3}
 &\sum_{\mathbf n,\mathbf m\in\{0,\ldots,N\}^3}
 \left(\prod_i c_{n_i}c_{m_i}\right)\nonumber\\[-2pt]
 &\times\exp\!\left[-i\sum_i(n_i-m_i)(t-\phi_{j_i})
 -\frac{\kappa t}{2}\left(\sum_i\lambda_i(n_i-m_i)\right)^2\right].
 \label{eq:rawsum}
\end{align}
Positivity and normalization follow from \eqref{eq:raw}. In particular,
this is not a product of independently drift-averaged single-clock laws.
The squared sum in the exponent is the signature of the common draw.

\begin{lemma}[Uniform circular readout moment]\label{lem:moment}
For the readout \eqref{eq:povm}, the shorter-arc error
$u=d_{\Torus}(\phi_j,\theta)$ satisfies
\begin{equation}
 \E_\theta u^2\le\frac{\pi^2}{2}(1-\cos(\pi/J))
 \le\frac{\pi^4}{4J^2}
 \label{eq:moment}
\end{equation}
for every real $\theta$.
\end{lemma}
\begin{proof}
The finite Fourier sum in \eqref{eq:conditional} selects exactly adjacent
occupations in the first harmonic; since the occupation differences have
magnitude at most $N=J-2$, no extra wrap term can contribute. Thus
\begin{equation}
 \sum_{j=0}^{J-1} p_j(\theta)\cos(\phi_j-\theta)
 =\sum_{n=0}^{N-1} c_nc_{n+1}=\cos(\pi/J).
\end{equation}
For the second equality multiply the sine recurrence
$c_{n-1}+c_{n+1}=2\cos(\pi/J)c_n$ by $c_n$ and sum with boundary
values $c_{-1}=c_{N+1}=0$. Now $1-\cos u\ge2u^2/\pi^2$ for
$0\le u\le\pi$ and $1-\cos z\le z^2/2$, which proves the claim.
\end{proof}

With $Z=(\phi_{j_1},\phi_{j_2},\phi_{j_3})$ define the unobserved
mathematical error $\eta=d_\infty(Z,Y(t,X_t))$. The maximum squared
error is bounded by the sum of squared errors, so Lemma~\ref{lem:moment}
gives
\begin{equation}
 \E[\eta^2\mid t,x]\le B/J^2,\qquad B=3\pi^4/4.
 \label{eq:jointmoment}
\end{equation}
This holds for every $x$ and hence also after averaging over the full
Gaussian. It does not require unconditional independence of the errors,
which in general do not have that property.

\section{Global decoding with the full Gaussian tail}\label{sec:decode}

Set $R_J=\sqrt{8\kappa T\log J}$ and $s_J=s_{R_J}$ from
\eqref{eq:threshold}. Restrict only the decoder's candidates to the
strip $I\times[-R_J,R_J]$, not the actual random variable or state.
Uniformly on $I$, the Gaussian Chernoff bound gives
\begin{equation}
 \Prob_t(|X_t|>R_J)\le 2\exp[-R_J^2/(4\kappa T)]=2/J^2.
 \label{eq:tail}
\end{equation}

Use equally spaced endpoint-inclusive grids on $I$ and $[-R_J,R_J]$
with $\lceil TJ\rceil$ and $\lceil 2R_JJ\rceil$ subintervals,
respectively, so both spacings are at most $1/J$. For each observed $Z$,
select a grid pair $(\hat t,\hat x)$ minimizing $d_\infty(Z,Y(t',x'))$
over grid candidates $(t',x')$, with a fixed lexicographic tie rule.
Return $\hat t$; return $3T/2$ on the complementary POVM outcome.
This is a finite deterministic lookup rule or search, fixed before the
experiment and requiring no access to the drift. An approximate minimizer
within $1/J$ of the minimum also suffices, replacing $3/J$ below by $4/J$.

On $|X_t|\le R_J$ there is a grid point within $1/J$ in both coordinates
of $(t,X_t)$, so its phase distance from $Y(t,X_t)$ is at most $3/J$,
because $1+\max_i\lambda_i<3$. By minimality and the triangle inequality,
\begin{equation}
 d_\infty(Y(\hat t,\hat x),Y(t,X_t))\le 2\eta+3/J.
 \label{eq:decode}
\end{equation}
For all sufficiently large $J$ we have $3/J\le s_J/2$, since
$s_J^{-1}=O(1+(\log J)^{3/2})$ for fixed model parameters. On the event
$G=\{|X_t|\le R_J,\ \eta\le s_J/4\}$, Lemma~\ref{lem:stability}
therefore gives $|\hat t-t|\le C(2\eta+3/J)$. On its complement the
loss is at most $T$, because the reported time always lies in $I$.
Equations~\eqref{eq:jointmoment} and \eqref{eq:tail} yield
\begin{equation}
 \Prob_t(G^c)\le \frac{2}{J^2}+\frac{16B}{J^2s_J^2}.
\end{equation}
Using $\E_t\eta\le\sqrt B/J$ we obtain the explicit unconditional
risk bound
\begin{equation}
 \boxed{\sup_{t\in I}\E_t|\hat t-t|
 \le \frac{C(2\sqrt B+3)}{J}
 +\frac{T}{J^2}\left(2+\frac{16B}{s_J^2}\right).}
 \label{eq:upper}
\end{equation}
This holds when $3/J\le s_J/2$; otherwise the midpoint gives the bound
$T/2$. Since $s_J^{-2}=O(1+(\log J)^3)$, the second term is
$o(J^{-1})$. With $J=\lfloor 2E/3\rfloor+2$ we obtain
$\risk_E^{(3)}=O(E^{-1})$ uniformly on $I$.

All events, including arbitrarily large drift and erroneous winding
recovery, enter the loss. There is no conditioning on success or
assumption of a small-noise subensemble. The finite-grid construction is
an existence protocol, not an optimized implementation; the conservative
arithmetic threshold can require very large $E$ before the asymptotic
bound is useful.

\section{Matching converse for arbitrary mean-bounded states}
\label{sec:converse}

\begin{lemma}[Mean-energy lower bound]\label{lem:lower}
For the three-clock experiment and any $E\ge0$,
\begin{equation}
 \risk_E^{(3)}\ge \frac14\min\left\{T/2,\frac{1}{32(E+1)}\right\}.
 \label{eq:lower}
\end{equation}
\end{lemma}
\begin{proof}
Take $t=T$ and $t'=T+\Delta$, where
$\Delta=\min\{T/2,1/[32(E+1)]\}$. For any normal input with
$\Tr(\rho H)\le E$, let $\ket\Psi$ be a purification. Since $H\ge0$
and $1-\cos y\le |y|$,
\begin{align}
 &\norm{[(\ee^{-i\Delta H}-1)\otimes\mathbf1]\ket\Psi}^2\nonumber\\
 &\hspace{18mm}=2\Tr[\rho(1-\cos(\Delta H))]\le2\Delta E.
\end{align}
Writing $D(\sigma,\sigma')=\tfrac12\norm{\sigma-\sigma'}_1$ for trace
distance, the pure-state vector distance bounds trace distance and
partial trace contracts it. Hence
\begin{equation}
 D(\rho,\ee^{-i\Delta H}\rho\ee^{i\Delta H})\le\sqrt{2\Delta E}.
\end{equation}
The bounded observable $1-\cos(\Delta H)$ is bounded spectrally by
$\Delta H$; the latter is used only through its first moment. No finite
second moment or maximum charge was assumed.

Compare first with the output at $t'$ using $g_t$ in place of $g_{t'}$
only as an intermediate mathematical state. By commutation of $H$ and
$L$ and contractivity under random-unitary averaging, this costs at most
$\sqrt{2\Delta E}$ in trace distance. Restoring the correct drift law
costs at most $\|g_t-g_{t'}\|_{\TV}$, where total variation of two
probability densities is half their $L^1$ distance. Direct differentiation
of the normal density gives
\begin{equation}
 \partial_v g_v(x)=\frac{g_v(x)}{2v}
                     \left(\frac{x^2}{\kappa v}-1\right),\qquad
 \int_{\R}|\partial_v g_v(x)|\,\dd x\le1/v,
\end{equation}
using $\E|Z_0^2-1|\le2$ for $Z_0\sim\mathcal N(0,1)$. Hence
$\|g_t-g_{t'}\|_{\TV}\le \tfrac12\int_t^{t'}\dd v/v\le\Delta/(2T)$.
Combining the two bounds gives
\begin{equation}
 D(\rho_t,\rho_{t'})\le \sqrt{2\Delta E}+\frac{\Delta}{2T}
 \le \frac14+\frac14=\frac12.
 \label{eq:trace}
\end{equation}
The intermediate state was not a time-independent approximation to the
actual noise channel; \eqref{eq:trace} includes its variation with time.

Under any terminal POVM, the two output laws have total variation at most
$1/2$, hence common subprobability mass at least $1/2$ (take the minimum
of their densities with respect to their sum). The absolute-loss triangle
inequality then gives maximum expected loss at least $\Delta/4$.
The pair of times is legal and the bound is uniform in every allowed
input and measurement, proving \eqref{eq:lower}.
\end{proof}

Together \eqref{eq:upper} and \eqref{eq:lower} give the asserted
three-clock order, with lower bound $1/[128(E+1)]$ for sufficiently large
$E$. Lemma~\ref{lem:floor} gives the two-clock order. The nondegeneracy of
both noise generators was verified in Sec.~\ref{sec:arithmetic}.
This completes the proof of Theorem~\ref{thm:main}.

\section{Relation to previous work and scope}\label{sec:discussion}

\paragraph{Global versus local estimation.}
Phase diffusion and collective-dephasing estimation have been studied in
optical and Bayesian settings \cite{genoni,macieszczak}. Faist et al.'s
noisy time--energy uncertainty relation addresses local sensitivity and
information leakage \cite{faist}. The present proof concerns a different
quantity: a worst-case absolute loss over a fixed real interval. The
Gaussian law in \eqref{eq:channel} retains its exact time dependence.
No local QFI bound would by itself exclude the two-clock winding
ambiguity, and the paired theorem does not contradict local sensitivity
relations or claim a universal Heisenberg law.

\paragraph{Noise protection and distributed sensing.}
Differential interferometry and decoherence-free encodings already supply
powerful strategies in correlated noise \cite{landini,lidar}. In the
closely related broad-prior distributed sensing work of W\"olk, Sekatski
and D\"ur \cite{wolk}, multilevel protected encodings can exploit timed
local flips to realize effective noninteger interactions when the
available spin projections do not cancel noise exactly. That control
permission, and ancillary degrees of freedom used in some constructions,
are not part of our passive fixed-coupling model. The cost considered
there is also Bayesian, rather than the minimax real-time absolute loss
of \eqref{eq:risk}. Approximate decoherence-free subspaces and distributed
multiparameter sensing have been developed by Hamann, Sekatski and D\"ur
\cite{hamann,hamannmulti}. The two-clock example here demonstrates why
approximate protection of selected coherences is insufficient for global
identifiability. The successful three-clock protocol instead leaves the
common drift present and extracts enough phase information to decode its
winding jointly with time. It neither assumes an exact noise-null axis
nor proves superiority over optimized sensing with other permissions.

\paragraph{Phase measurements and winding recovery.}
Sine-state phase estimation and global multiphase protocols are established
\cite{berry,chesi}. The product state and discrete Fourier readout here
use those elementary phase-resolution ideas. Classical multi-frequency
phase unwrapping, including nearest-lattice-point and robust modular
recovery, is likewise established \cite{mckilliam,orthographic,closedform}.
Correlated dual-species interferometry already handles unequal scale
factors \cite{barrett}; additional ensembles have been used or proposed
to extend dynamic range and improve clock stability by different sensing
times, responses or coherent controls \cite{rosenband,ensembles,latticeclock}.
Recent recursive unwrapping for differential atom interferometry exploits
joint likelihood and temporal correlations over successive measurements
\cite{jiang}. We use none of those additional sensing rounds. The narrow
contribution of the paired theorem is the combination of a full-unitary
all-state alias obstruction with an explicit algebraic separation bound
for fixed immutable couplings, a one-shot finite quantum readout, an
unbounded time-dependent Gaussian nuisance and an order-matching converse
under a true mean cap. The elementary field norm and nearest-grid decoder
are not proposed as new number-theoretic or unwrapping methods. We do not
claim an advantage over an ideal classical wrapped-phase observer.

\paragraph{Reference and physical assumptions.}
The quantum channel and readout assume a calibrated phase convention.
Reference-frame uncertainty can itself act as an estimation channel
\cite{safranek}; an independent uniform common time-phase twirl is not the
single Gaussian displacement of \eqref{eq:channel}. Enforcing
number-invariant preparations or measurements, or including the cost and
back-action of an autonomous finite reference, defines a different
experiment. The theorem does not establish that the required preparation
and phase-sensitive readout can be implemented by such a reference. Nor
is a fixed nonvanishing calibration error in the irrational couplings or
readout included. The third coefficient is specifically $\sqrt3$; the
proof does not assert the rate for arbitrary third clocks. The restriction
$T<2\pi$ is material, the Gaussian variance coefficient is fixed and
strictly positive, and no simultaneous asymptotics in these parameters
are claimed.

\section{Conclusion}

With two clocks, the entire conditional unitary repeats at a fixed
nonzero time difference and shifted drift, producing a positive overlap
of the possible records even at unlimited energy. With the prescribed
third clock, quantitative control of near returns of the three-phase
surface permits uniform real-time decoding at inverse mean energy. The
unconditional mean absolute minimax orders are different although neither
experiment possesses a nontrivial passive exact noiseless code. The
proof establishes these orders, not their optimal leading constants or
a matching three-clock root-mean-square rate. The literature comparison
is a targeted comparison with related primary work, including some
abstract-level comparisons, not exhaustive novelty clearance; no
publication-priority claim is made.

\paragraph{Reproducibility.}
All bounds are analytic and use only the model parameters. Equations
\eqref{eq:sine}--\eqref{eq:rawsum} specify the finite preparation and
entire raw outcome law. Equations~\eqref{eq:threshold}, \eqref{eq:tail}
and the endpoint-inclusive grid rule specify the decoder; the explicit
norm polynomial \eqref{eq:normpoly} certifies its separation bound.
The analytic estimates \eqref{eq:floor}, \eqref{eq:upper} and
\eqref{eq:lower} can be evaluated without external data or simulations.
No numerical extrapolation is used in the proof.

\section*{Declarations}
\noindent\textbf{Funding.} No external funding.\\
\textbf{Conflicts of interest.} The author declares no conflicts of interest.\\
\textbf{Data availability.} All proofs and constructions are included in the article. No external dataset was used.\\
\textbf{AI assistance.} The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work. The author is responsible for the manuscript.

\end{document}